\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,xcolor}
\definecolor{ink}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfstartview=FitH,pdfcreator={},pdfproducer={}]{hyperref}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\TF}{\mathrm{tf}}
\newcommand{\R}{\mathbb R}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi: #1}}
\allowdisplaybreaks[1]
\makeatletter
\g@addto@macro\@settitle{%
  \nobreak\vskip 7pt
  {\centering\normalfont\small\itshape
   Spectral Localization, Finite Multiplicity on Regular Bands\\
   and the Absence of Singular Continuous Tidal Response\par}}
\makeatother
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\begin{document}
\title[Quadrupole modes and tidal relaxation]{Quadrupole Modes and Tidal Relaxation in Spherical Vlasov--Poisson Equilibria}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{2 January 2027. \href{https://doi.org/10.5281/zenodo.25907031}{DOI 10.5281/zenodo.25907031}}
\begin{abstract}
We study the linear quadrupole response of smooth compact spherical Vlasov--Poisson equilibria to a suddenly applied tide. The frequencies of modes with a nonzero quadrupole lie in a compact set separated from zero. On compact positive intervals away from finitely many orbital thresholds, the field controls the particle norm of every degree-two eigenmode. The corresponding point spectrum has finite total multiplicity. We prove that the scalar tidal measure has no singular continuous component. The response thus splits into a uniformly convergent sum of persistent oscillations and a term that tends to zero. We characterize the largest surviving exterior signal by a sequence of bounded field problems. Whether any of the equilibria considered here has a visible mode remains open.
\end{abstract}
\maketitle
\enlargethispage{2pt}
\section{What a sudden tide measures}
In a collisionless stellar system a density moment can decay while the particle perturbation retains its energy. We ask which undamped oscillations can be detected by the exterior quadrupole. The distinction matters for the nonlinear small-body limit of \cite[Theorem~11]{SB}, where absence of such oscillations is sufficient for mean-square tracking by an initially spherical cloud. We study one isolated equilibrium. No nonlinear limit theorem is assumed.

Murali and Tremaine \cite{MT} studied the static response to slowly applied perturbations. Here the tide is switched on at time zero. The oscillations in \cite{HRS} illustrate the dependence on equilibrium and symmetry. In degree two, self-gravity couples several orbital frequencies through one Newton potential.

\smallskip\noindent\textbf{Relation to earlier spectral results.}
Following the Birman--Schwinger strategy of Kunze \cite{Kunze}, we eliminate the particle variable in \eqref{fullfield}. At real transport frequencies the reconstructed perturbation must also be square integrable. A principal value identity alone loses this condition.

Moreno, Rioseco and Van Den Bosch \cite[Theorems~1.1 and~1.2]{MRV} identify the absolutely continuous spectrum in the radial sector by a relative trace-class argument and give criteria for oscillatory modes. In the discussion following Theorem~1.1 of their preprint they leave open the exclusion of singular continuous spectrum for that radial operator. Our Theorem~\ref{reg} concerns a different spectral measure, generated by a degree-two tide. It excludes a singular continuous part for this observable without deciding the radial question.

For radial perturbations, Had\v zi\'c, Rein, Schrecker and Straub \cite{HRSS} exclude embedded eigenvalues for polytropic index $k>1$ and sufficiently small matter amplitude in a model with a central point mass and fixed angular momentum modulus. Chaturvedi and Luk \cite{CL} study linear and nonlinear phase mixing under an external Kepler potential. Our equilibrium is self-gravitating without a central mass, angular momenta vary, and the quadrupole couples several orbital branches.

For plane-symmetric polytropes and King states, Weder \cite{Weder} identifies the absolutely continuous spectrum of the Antonov operator, proves completeness of the wave operators and confines the embedded singular spectrum to a closed null set. A null set can carry singular continuous mass. In the spherical problem we obtain a countable exceptional set for the quadrupole response measure. This rules out a singular continuous part for that measure while allowing isolated embedded modes on regular bands.

\smallskip\noindent\textbf{Results.}
Theorem~\ref{loc} localizes the observable frequencies. Theorem~\ref{reg} gives the spectral decomposition. Its proof first controls the orbital coefficients in a frequency coordinate, including at radial and circular boundary orbits. This permits passage to real frequencies in the field equation. A zero of that equation must have a vanishing resonant trace, which recovers an actual particle mode. The result concerns one scalar response measure. It gives no global bound on the number of eigenvalues accumulating at thresholds.

\section{Equilibrium and Hilbert spaces}
Write $\mathcal V\rho(y)=\int\rho(y')/|y-y'|\,dy'$. For a nonnegative function $\varphi$ on $\R$ that vanishes on $(-\infty,0]$ put
\begin{equation}\label{G}
 G(q)=\int_{\R^3}\varphi\bigl(q-\tfrac12|w|^2\bigr)\,dw
     =4\pi\sqrt2\int_0^q\varphi(s)(q-s)^{1/2}\,ds\quad(q>0).
\end{equation}

\begin{lemma}\label{seedlemma}
Let $\varphi(s)=\sqrt s\,e^{-\sigma/s}$ for $s>0$. For each mass $m>0$ and all sufficiently small $\sigma>0$, there is a strictly decreasing radial profile $q$ with $q(0)=A_*>0$ and a transverse first zero $R_*$ such that
\[
 f(y,w)=\varphi\bigl(q(|y|)-\tfrac12|w|^2\bigr)
\]
is a smooth compactly supported steady state of the gravitational Vlasov--Poisson system with density $\rho_f=G(q)$, mass $m$ and potential $\mathcal V\rho_f=q-E_*$, where $E_*=-m/R_*$. For the radial solution $q_A$ with central value $A$ and first zero $R_A$, the mass $M(A)=-R_A^2 q_A'(R_A)$ satisfies $M'(A_*)>0$.
\end{lemma}
\begin{proof}
Begin with $\varphi(s)=s_+^{1/2}$, so $G=c_0q_+^2$ with $c_0>0$. The radial equation
\[
 q''+2q'/r=-4\pi G(q),\quad q(0)=A>0,\quad q'(0)=0
\]
has a finite transverse first zero. While positive $q$ decreases, and $-q'\ge crq^2$ implies $q=O(r^{-2})$ if it stays positive forever. Yet any fixed positive interior mass gives $-q'\ge c'/r^2$ at large radii. Since $q\to0$ as $r\to\infty$, integration from $r$ to infinity gives $q\ge c'/r$, a contradiction. The scaling $q_A(r)=Aq_1(\sqrt Ar)$ shows that the mass at the first zero is a positive constant times $\sqrt A$, so its derivative in $A$ is positive.

For $\varphi(s)=\sqrt s\,e^{-\sigma/s}$ the integral \eqref{G} and its first derivative converge uniformly on bounded intervals as $\sigma\downarrow0$, by the integrable derivative kernel. Radial solutions and their derivatives in $A$ converge on finite intervals by the twice integrated equation with inner measure $r^2dr$. Choose a small closed interval about the unperturbed central value on which the endpoint masses straddle $m$. Transversality gives uniform convergence of the first zeros and their $A$-derivatives there. Thus the endpoint masses still straddle $m$ and $M'$ stays positive for small $\sigma$. Choose $A_*$ with $M(A_*)=m$. Outside $R_*$ extend $q$ by $m/r-m/R_*$. Then $q=\mathcal V\rho_f+E_*$. Since $\varphi$ is smooth on $\R$ and its argument is constant along characteristics, $f$ is a smooth steady state.
\end{proof}

Fix such an equilibrium. Write $R_*$ for its radius, $V=\mathcal V\rho_f$, $\rho_f=\int f\,dw$, $E_*= -m/R_*$ and $E=|w|^2/2-V(y)$. Use
\[
 \mathcal A=\{E<E_*\},\quad \beta=\varphi'(E_*-E),\quad
 p=\int\beta\,dw=G'(q),\quad
 \mathcal X=L^2(\mathcal A,\beta\,dy\,dw).
\]
The law is extended by zero at nonpositive arguments. Inner products are linear in the first argument. The simultaneous rotation action on $(y,w)$ gives the isotypic space $\mathcal X_2$ of degree two, including all copies. Let $X=w\cdot\nabla_y+\nabla V\cdot\nabla_w$ denote the generator of composition with the steady characteristics. This flow is complete, preserves the weighted volume and induces a strongly continuous unitary group by density of smooth functions. Thus $T=-iX$ is self-adjoint. Write $\mathcal N=\ker X$.

Let $\mathcal H$ be the degree-two subspace of $\dot H^1(\R^3)$ harmonic outside $R_*$, with squared norm $\int|\nabla W|^2/(4\pi)$. The inclusion $JW(y,w)=W(y)$ is compact by local Rellich compactness and bounded $p$. Integration by parts gives
\[
 J^*g=\mathcal V\int\beta g\,dw,\qquad
 \mathcal K=JJ^*,\qquad \mathcal B=1-\mathcal K .
\]
The density is in spatial $L^2$ by velocity Cauchy--Schwarz. In particular radial evaluations away from zero are continuous in field energy. We use the same letter for a position field and its restriction when the space is clear.

\begin{lemma}\label{density}
On $\mathcal X_2$ one has $0\le\mathcal K\le3/5$.
\end{lemma}
\begin{proof}
Velocity Cauchy--Schwarz contracts $g$ to $(\int\beta g\,dw)/\sqrt p$ in spatial $L^2$. The Newton form there in angular degree $l$ has kernel on $r^2dr$
\[
 K_l(r,s)=\frac{4\pi\sqrt{p(r)p(s)}}{2l+1}\frac{\min(r,s)^l}{\max(r,s)^{l+1}} .
\]
Differentiating the background equation shows that $e=\sqrt p(-q')>0$ satisfies $K_1e=e$. Applying $2|u(r)u(s)|\le |u(r)|^2e(s)/e(r)+|u(s)|^2 e(r)/e(s)$ under the integral gives the norm bound one for $K_1$. Since $K_2\le(3/5)K_1$ pointwise, applying this estimate to absolute values proves the claim. Positivity follows from the Dirichlet identity.
\end{proof}
Use $(g,h)=\langle\mathcal Bg,h\rangle$ and its norm $\|\cdot\|_B$. The linearized evolution of the perturbation $\beta g$ in this sector is $g'=-X\mathcal Bg$. The operator $D_B=T\mathcal B$ with domain $\mathcal Bg\in D(T)$ is self-adjoint in energy. Indeed it is unitarily equivalent to $\mathcal B^{1/2}T\mathcal B^{1/2}$, self-adjoint on its natural domain since the outside factors are bounded and boundedly invertible. Denote the evolution by $U(t)=e^{-itD_B}$ and the energy projection at frequency $\lambda$ by $P_\lambda$. A nonzero-frequency eigenvector is visible if
\[
 \int (yy^T)^{\TF}\beta g\,dy\,dw\ne0 ,
\]
where $\TF$ removes the trace. By the Newton expansion this is equivalent to $J^*g$ having nonzero exterior field.

\section{Orbital variables and the step response}
\begin{lemma}\label{invariants}
Functions $\eta(E,y\times w)$ with $\eta$ smooth and compactly supported in $\{E<E_*,\ y\times w\ne0\}$ are dense in $\mathcal N$.
\end{lemma}
\begin{proof}
\emph{The orbits.} Put $l=|y\times w|$ and $m(r)=4\pi\int_0^rs^2\rho_f(s)\,ds$. The effective potential $U_l(r)=-\mathcal V\rho_f(r)+l^2/(2r^2)$ has derivative $(rm(r)-l^2)/r^3$. Since $rm(r)$ is strictly increasing, $U_l$ has a unique critical point, a minimum. Every orbit in $\mathcal A$ stays in $q>0$, that is, in $r<R_*$. Let $E_0=-\mathcal V\rho_f(0)$. The pairs $(E,l)$ of noncircular orbits with $l>0$ form the connected open set
\[
 \Omega=\{E_0<E<E_*,\ 0<l<l_c(E)\}
\]
with $l_c$ continuous. Indeed the circular energy $E_c(r)=-\mathcal V\rho_f(r)+m(r)/(2r)$ increases from $E_0$ to $E_*+m/(2R_*)$, since $2E_c'=m/r^2+m'/r>0$. Hence $l_c(E)^2=r m(r)$ at the unique $r$ with $E_c(r)=E$. In particular only circular radii with $E_c(r)<E_*$ are needed. On this set there are two simple turning points $r_-<r_+$.

\smallskip\noindent\emph{Analyticity.} For $q>0$ substitute $s=qu$ in \eqref{G}. The integrand extends holomorphically to a small complex disc about any $q>0$ and is dominated there by an integrable function, because of the factor $e^{-\sigma/(qu)}$. So $G$ is real analytic on $(0,\infty)$, and the radial equation makes $q$ and $U_l$ analytic for $0<r<R_*$. Let $\Theta(E,l)$ be the increment of the azimuth in one radial period. Factor $2(E-U_l(r))=(r-r_-)(r_+-r)\,k(r)$ with $k>0$ analytic, and put $r=\frac12(r_-+r_+)-\frac12(r_+-r_-)\cos\theta$. This removes the square roots at the endpoints, and $\Theta$ and the radial period are analytic on $\Omega$.

\smallskip\noindent\emph{$\Theta$ is not constant.} Approach a circular orbit with $E_c(r)<E_*$ at fixed $l$. In the cosine substitution the factor $k$ tends uniformly to $U_l''(r)$ by the second divided-difference formula. Thus $2\int_0^\pi l/(r(\theta)^2\sqrt{k(r(\theta))})\,d\theta$ gives $\Theta\to2\pi\,\omega_c/\kappa_c$ with $\omega_c^2=m(r)/r^3$ and
\[
 \kappa_c^2=U_l''(r)=\omega_c^2+4\pi\rho_f(r).
\]
The density decreases strictly, so $4\pi\rho_f(r)<3m(r)/r^3$ and $\omega_c/\kappa_c>\frac12$ for $r>0$, with limit $\frac12$ as $r\downarrow0$. Hence $\Theta$ is not constant on $\Omega$. By analyticity each level $\{\Theta=2\pi c\}$ has measure zero, and so has the set where $\Theta/2\pi$ is rational.

\smallskip\noindent\emph{Conclusion.} Circular orbits, orbits with $l=0$ and orbits with rational $\Theta/2\pi$ have phase measure zero. On the remaining set we use as coordinates $E$, the vector $y\times w$, the radial phase, and the azimuth reduced by its periodic part. To see the disintegration, write $w=w_r n+w_\perp$ with $n=y/r$. In polar coordinates $dy\,dw=l\,dr\,dw_r\,dl\,d\omega(n)\,d\alpha$, where $\alpha$ is the direction of $w_\perp$. Rotation invariance replaces the last two measures by area on the unit normal to the orbital plane and azimuth in the plane. On the two radial branches $|dw_r|=dE/|w_r|$ at fixed $r,l$, and $dr/|w_r|$ gives elapsed radial time in absolute value. After integrating both angles and a full radial cycle this gives $8\pi^2 l P(E,l)\,dE\,dl$, with $P$ the radial period. The turning points are null sets and the endpoint singularities are integrable. Conditional on the integrals, radial time modulo $P$ and azimuth are uniform. Subtracting the periodic part of the azimuth preserves that measure. For fixed $E$ and $y\times w$ the flow is a linear flow on a two-dimensional torus with irrational frequency ratio. Impose invariance first at rational times on a common full-measure set of fibres, then use continuity of translations in fibre $L^2$. A square integrable invariant function is constant on almost every such torus, by its Fourier series. So it is a function of $(E,y\times w)$. Smooth compactly supported functions are dense in $L^2$ of the image measure.
\end{proof}

For a real trace-free symmetric matrix $E$ (distinct from the energy variable) let $H_E=y^TEy/2$ and $u_E=(1-P_0)\mathcal B^{-1}H_E$. The potential $H_E$ belongs to the transport domain since the seed has bounded position and velocity support. The vector $u_E$ is nonzero for $E\ne0$, because $XH_E=w^TEy$ is not identically zero. It is the unique stationary forced response orthogonal in energy to the zero space.
One can test the entire visibility hypothesis using just one forcing direction. The following reduction applies to the exact linearized equation in fast time, without a discretization or spectral assumption.

\smallskip\noindent\textbf{Step response criterion.}
Fix any nonzero real symmetric trace-free $E$, set $H=H_E$ and $v=u_E$, and write $\|\cdot\|_B$ for the energy norm above. Let $g$ solve
\[
 g'+X\mathcal B g=XH,\qquad g(0)=0,\qquad
 r(t)=\frac{\langle g(t),H\rangle}{\langle v,H\rangle}.
\]
Then the absence of visible modes is equivalent to
\begin{equation}\label{stepcrit}
 \lim_{L\to\infty}L^{-1}\int_0^L |1-r(t)|^2\,dt=0 .
\end{equation}
In particular, it suffices to prove this along one unbounded sequence of lengths.

\begin{proof}
Since the zero space of $D_B$ is $\mathcal B^{-1}\mathcal N$ in this sector, $\mathcal Bv-H$ is invariant and $v\perp\mathcal N$ in the original metric. Thus $v=(1-P_0)\mathcal B^{-1}H$ and $X\mathcal Bv=XH$. In particular $\langle v,H\rangle=\|v\|_B^2>0$. It follows that $g(t)=v-U(t)v$, and
\[
 1-r(t)=(U(t)v,v)/\|v\|_B^2
       =\int e^{-it\lambda}\,d\mu_E(\lambda)
\]
for a probability measure with no atom at zero. Squaring and integrating, the averaged exponential tends to the indicator of the diagonal and is bounded by one. Dominated convergence gives the limit $\sum_\lambda\mu_E(\{\lambda\})^2$, where $\mu_E(\{\lambda\})=\|P_\lambda v\|_B^2/\|v\|_B^2$ and $P_\lambda$ projects onto frequency $\lambda$. For such an eigenvector $b$ at nonzero frequency, $(b,v)=\langle b,H\rangle$. If this vanishes throughout the eigenspace, it also vanishes with $E$ replaced by any rotation of $E$, since rotations commute with both operators. These rotations span the real trace-free symmetric matrices by irreducibility of the degree-two harmonics. Hence the whole eigenspace is invisible. The converse follows by the same pairing.
\end{proof}

\smallskip\noindent\textbf{A sufficient estimate with an explicit error term.}
For a differentiable trial curve $w$ in the generator domain approximating $U(t)v$, put
\[
 d_L=\biggl(\|w(0)-v\|_B+
 \int_0^L\|w'+X\mathcal Bw\|_B\,dt\biggr)/\|v\|_B .
\]
Assume the residual is continuous. Duhamel's formula and unitarity bound the normalized state error by $d_L$ throughout the interval. Every atom satisfies
\[
 \mu_E(\{\lambda\})\le d_L+
 \left(\frac{2}{L}\int_0^L(1-t/L)
 \frac{|(w(t),v)|^2}{\|v\|_B^4}\,dt\right)^{1/2}.
\]
Indeed the triangular average of $e^{it\lambda}(1-r(t))$ on $[-L,L]$ with weight $(1-|t|/L)/L$ integrates the nonnegative kernel
$\left|\int_0^L e^{it(\lambda-\xi)}dt/L\right|^2$ against $\mu_E(d\xi)$. This kernel equals one at $\xi=\lambda$. Apply the state error bound and weighted Cauchy--Schwarz. A sequence driving the right side to zero would suffice. This requires an estimate in the full space, including omitted orbital and radial components. A small residual in a projected equation alone gives no such certificate.

\section{Orbital resonances and localization of visible modes}
We now restrict the frequencies that have to be tested in the step response criterion. The constants in this argument may depend on the fixed smooth seed, including its smoothing parameter. Write $V=\mathcal V\rho_f$ for its background potential, $P$ for the radial period, $\Omega_r=2\pi/P$ and $\Omega_\phi=\Theta/P$. Use the orbital coordinates of Lemma~\ref{invariants}.

\begin{theorem}[Frequency localization]\label{loc}
For each seed of Lemma~\ref{seedlemma} there are $0<c_f<C_f<\infty$ such that every visible frequency satisfies
\begin{equation}\label{localband}
 c_f\le|\lambda|\le C_f .
\end{equation}
For a type-two eigenvector $g$ of nonzero frequency $\lambda$ put $W=\mathcal Kg$. Every orbital Fourier coefficient $W_{kj}$ vanishes at every interior resonance $k\Omega_r+j\Omega_\phi=\lambda$, including critical levels. Here $j=0,\pm2$ is the azimuthal index in the orbital plane.\end{theorem}

\begin{proof}
\emph{Field identity and traces.}
Conjugating if necessary take $\lambda>0$. For the frequency bound assume visibility, so $W\ne0$ by the Newton expansion. The trace argument below also applies to an invisible eigenvector with nonzero field. If its field is zero all trace identities are automatic. Normalize the field so that
\[
 1=\frac1{4\pi}\int_{\R^3}|\nabla W|^2=\langle g,W\rangle,
 \qquad \|W\|_{\mathcal X}^2\le 3/5 .
\]
The second assertion follows from $\mathcal K^2\le(3/5)\mathcal K$ on type two. The field is in the transport domain since speeds and $p$ are bounded and the spatial gradient is square integrable (approximate locally by smooth potentials). Its spatial harmonics have degree two by equivariance. In each orbital plane these restrict to the three indicated indices. Write $\omega=k\Omega_r+j\Omega_\phi$ and use the probability measure on orientations together with $d\nu=8\pi^2\beta lP\,dE\,dl$. Fourier expansion on the tori gives
\begin{equation}\label{orbid}
 (\omega-\lambda)g_{kj}=\omega W_{kj},\qquad
 \frac25\le 1-\|W\|_{\mathcal X}^2
 \le \sum_{k,j}\int_{\omega>\lambda}
       \frac{\lambda |W_{kj}|^2}{\omega-\lambda}\,d\nu .
\end{equation}
Orientation averaging is implicit. Indeed subtract $|W_{kj}|^2$ from the real part of $g_{kj}\overline{W_{kj}}$ and discard the nonpositive terms. At equality of frequencies the field coefficient is zero almost everywhere there, even if the level has positive measure. The original products are absolutely summable by Cauchy--Schwarz.

Locally in the interior the coefficients are continuous in actions and orientation, choosing a smooth local frame. This follows by the turning point substitution below and one-dimensional Sobolev continuity of the radial amplitudes away from zero. If a coefficient were nonzero at a resonance it would be bounded away from zero in a neighborhood, also on an open set of orientations. The frequency difference there is bounded above in modulus by a constant times the distance to the resonant action. The Fourier equation would force a nonintegrable inverse square in two action variables, since the phase density is locally positive. A positive-measure zero set of the denominator already contradicts the equation in this neighborhood. This proves the trace assertion without a regular-value assumption.

\smallskip\noindent\emph{Geometry of the turning points.}
Set $z=r^2$, $F(z)=2zV(\sqrt z)$, $a=r_-^2$, $b=r_+^2$. The line interpolating $F$ at $a,b$ is $l^2-2Ez$. Direct differentiation gives
\[
 -2F''(z)=m(r)/r^3+4\pi\rho_f(r).
\]
Consequently $-F''$ and $F'''$ are bounded above and below by positive constants on $[0,R_*^2]$. Indeed $m/r^3=4\pi\int_0^1s^2\rho_f(rs)\,ds$, and the derivative of $\rho_f(\sqrt z)$ is strictly negative up to but excluding the outer endpoint, including at zero by $G'(q(0))>0$ and the radial equation. The integral retains a strictly negative derivative at the endpoint. Smoothness in $z$ at zero follows from smooth radial symmetry.

Use divided differences, with repetitions interpreted by continuity, and put
\[
 D(z)=-F[a,b,z],\quad F(z)+2Ez-l^2=(z-a)(b-z)D(z),\quad
 z=a+(b-a)(1-\cos u)/2 .
\]
The simplex integral for a second divided difference (obtained by integrating the first derivative formula twice) gives $D\asymp1$ and each partial derivative with respect to its three separate arguments strictly negative and bounded away from zero. In fact the integrand is $-F''$ at a convex combination, and differentiation weights $-F'''$ by the corresponding barycentric coordinate. All derivatives needed below are bounded. We have
\[
 E=-F[a,b]/2,\quad l^2=abD(0),\quad
 P=\int_0^\pi D(z)^{-1/2}\,du,\qquad
 \Theta=\int_0^\pi\frac{l\,du}{z\sqrt{D(z)}} .
\]
Here $dt=du/(2\sqrt D)$ on the outward branch. Both partial derivatives of $E$ are positive and bounded away from zero by the first divided difference formula. The phase measure has bounded density in $da\,db$ since $l\,dl\,dE$ uses half the absolute Jacobian of $(l^2,E)$, and $\beta$ is bounded. In the interior the Jacobian is nonzero, by differentiating the two simple root equations. For fixed $a$ the allowed $b$ range is $a<b<B(a)$ with $E(a,B(a))=E_*$. For fixed $b$ one may always decrease $a$ to zero. These facts follow from monotonicity and the radial turning point at $R_*$ for $a=0,E=E_*$. In particular
\begin{equation}\label{turnest}
 P\asymp1,\qquad \partial_b\Omega_r\le-c<0,\qquad \beta\le C(B(a)-b).
\end{equation}
For the last estimate use smooth vanishing at cutoff. For the middle one differentiate $P$ at fixed $a$ including the nonnegative derivative of $z$.

Subtracting the integral with $D(z)$ replaced by $D(0)$ gives
\[
 \Theta=\pi+\sqrt{ab}\,J(a,b),\qquad
 J=\sqrt{D(0)}\int_0^\pi
 \frac{D(z)^{-1/2}-D(0)^{-1/2}}{z}\,du .
\]
Here $\int_0^\pi du/z=\pi/\sqrt{ab}$. The quotient extends smoothly and $J\asymp1$. Thus $|\partial_b\Omega_\phi|\le C$ since $a\le b$. Also $\Theta$ is uniformly below $2\pi$. To see strict inequality on noncircular orbits with $a>0$, write $v=1/r$ as a function of azimuth. The central force equation gives $v''+v=m(1/v)/l^2$. Its derivative $v'$ solves a linear oscillator equation with coefficient $1+m'(1/v)/(l^2v^2)>1$. Consecutive zeros are separated by less than $\pi$ by Sturm comparison. On circular orbits use $\omega_c/\kappa_c<1$ from Lemma~\ref{invariants}, since the largest allowed circular radius is strictly inside $R_*$. At $a=0$ the extended angle is $\pi$. Compactness gives the uniform assertion.

\smallskip\noindent\emph{Uniform field bounds.}
The field energy controls $\int_0^\infty r^2|w'(r)|^2dr$ for each of the five radial amplitudes $w$ in a fixed orthonormal harmonic basis. They vanish at infinity. On $r\ge\sqrt a$ this bounds their suprema and total variations by $Ca^{-1/4}$, by Cauchy--Schwarz. For a radial angle Fourier coefficient the integrand is a linear combination of amplitudes times $e^{ij(\phi(t)-\Omega_\phi t)}$, with bounded orientation factors. The azimuth and its linear part have uniformly bounded variation in a period. Integration by parts in the radial angle therefore gives
\begin{equation}\label{bvest}
 |W_{kj}|\le C a^{-1/4}/(1+|k|).
\end{equation}
We also use, for two pairs of endpoints with distance $h$ and smaller inner endpoint $a_0>0$,
\begin{equation}\label{holdorb}
 |W_{kj}(a,b)-W_{kj}(a',b')|
 \le C(1+|k|)a_0^{-4}\sqrt h .
\end{equation}
Indeed use the same $u$ on both orbits, continued to $2\pi$, starting at periapsis. The time density and normalized radial phase have bounded parameter derivatives. The azimuth is the integral of $l/(2z\sqrt D)$, with derivatives bounded by $C a_0^{-2}$ since $z\ge a_0$ and $l=\sqrt{abD(0)}$. The radii differ by at most $Ch/\sqrt{a_0}$. Integrating $w'$ between them costs at most $C a_0^{-3/4}\sqrt h$. Combining these estimates proves the deliberately loose bound, with constants absorbing the finite diameter. The formulas for the phases extend to the whole endpoint triangle for this comparison.

\smallskip\noindent\emph{Low frequencies.}
By the bounds on $\Theta$ and $P$, all positive frequencies except $(k,j)=(-1,2)$ are uniformly bounded below. Their total contribution to \eqref{orbid} is $O(\lambda)$ as $\lambda\downarrow0$. Write $x=\sqrt a$ for the exceptional branch. Its frequency is
\[
 \omega=2\sqrt{ab}\,J/P=x\sqrt b\,L(x^2,b),\qquad L\asymp1
\]
with bounded first derivatives of $L$. On $x$ below a fixed small threshold, $\partial_x\omega\ge c\sqrt b$. Above it $\omega$ is bounded below. For each $b$ where the small-$x$ region contributes, there is a unique $x_0$ below the contributing points with $\omega(x_0,b)=\lambda$. It is interior, and $x_0\ge c\lambda$. The trace, \eqref{bvest} and \eqref{holdorb} imply, with $h=x-x_0>0$,
\[
 x|W_{-1,2}|^2\le C\min(1,\lambda^{-16}h).
\]
Using $da=2x\,dx$, the contribution is at most
\[
 C\lambda\int_0^{R_*^2}\frac{db}{\sqrt b}
 \int_0^{R_*}\min(1,\lambda^{-16}h)\frac{dh}{h}
 =O(\lambda(1+|\log\lambda|)).
\]
This contradicts \eqref{orbid} for sufficiently small $\lambda$.

\smallskip\noindent\emph{High frequencies.}
For $\lambda$ large, only positive $k\ge c\lambda$ contribute. For $k>C_1\lambda$ with $C_1$ sufficiently large, $\omega-\lambda\ge ck$ and \eqref{bvest} gives a total $O(\sum_{k>C_1\lambda}\lambda/k^3)=O(1/\lambda)$. In the remaining range $k\asymp\lambda$ we have $\partial_b\omega\le-ck$ by \eqref{turnest} and the bounded azimuthal derivative. Fix $a$. If the positive region reaches $B(a)$, then $\omega-\lambda\ge ck(B(a)-b)$ and the cutoff estimate in \eqref{turnest} cancels the denominator. This costs at most $Ca^{-1/2}/k^2$ after integration in $b$. Otherwise a nonempty positive region ends at an interior resonance $b_0$. With $h=b_0-b$, its cost is at most
\[
 C\int_0^{R_*^2}\min\{a^{-1/2}/k^2,\ k^2a^{-8}h\}\frac{dh}{h}
 \le \frac{Ca^{-1/2}}{k^2}(1+\log k+|\log a|).
\]
This uses the trace at $b_0$ and both field bounds. The logarithm is integrable against $a^{-1/2}da$. Summing over $k\asymp\lambda$ and the three azimuthal indices gives $O((1+\log\lambda)/\lambda)$, again contradicting \eqref{orbid}. This proves \eqref{localband}.
\end{proof}

\smallskip\noindent\textbf{Two tests on the remaining interval.}
Write $I_f=[c_f,C_f]$. Only finitely many pairs $(k,j)$ can resonate there since $\Omega_r$ has a positive lower bound and $\Omega_\phi$ is bounded. Nonresonant harmonics must still be included in the field equation.

First there is an exact scalar test. Let $\mu_E$ be the measure of the step response above (here $E$ denotes the forcing matrix), $z=s+i\eta$ with $\eta>0$, and define
\[
 h(z)=\int\frac{\xi}{\xi-z}\,d\mu_E(\xi),\qquad
 A_\eta(s)=\eta\,\operatorname{Im}\frac{h(z)-1}{z}
 =\int\frac{\eta^2}{(\xi-s)^2+\eta^2}\,d\mu_E(\xi).
\]
This is the normalized harmonic response. Indeed for $D_B=-iX\mathcal B$ the amplitude solves $(D_B-z)u=D_Bv$ and its normalized pairing with $v$ gives $h$. The measure is symmetric by conjugation for real forcing. We have
\begin{equation}\label{marker}
 \lim_{\eta\downarrow0}\sup_{s\in I_f} A_\eta(s)
 =\sup_{s\in I_f}\mu_E(\{s\}).
\end{equation}
The lower bound follows by retaining an atom. For the upper bound take a converging subsequence of maximizing centres. Away from its limiting point the kernels converge to zero and they are bounded by one. This proves the claim by dominated convergence off that point. On any grid with covering radius at most $\eta$, twice the largest sampled value bounds every atom in $I_f$, since the kernel at the nearest point is at least $1/2$. Thus certified grid maxima tending to zero would suffice. This is stronger than inspecting a fixed finite list of frequencies.

Second, a sufficient field estimate can exploit the vanishing traces. For a degree-two field $W$ of unit Dirichlet norm as in the proof set
\[
 Q_z(W)=\sum_{k,j}\int\frac{\omega}{\omega-z}|W_{kj}|^2\,d\nu,\qquad
 q_z(W)=\operatorname{Re} Q_z(W)-\operatorname{Im} Q_z(W).
\]
If at every $s\in I_f$ one has
\begin{equation}\label{signed}
 \liminf_{\eta\downarrow0}\sup_{\|W\|_{\rm Dir}=1}q_{s+i\eta}(W)<1,
\end{equation}
there is no visible mode. In fact at $s=\lambda$ the multiplier on the eigenfield gives $(\omega-\lambda)g_{kj}/(\omega-\lambda-i\eta)$. Its pairing with $W$ tends to $\langle g,W\rangle=1$ by dominated convergence and the trace property. The imaginary part therefore vanishes. The subtraction penalizes resonant contributions for positive frequencies. Condition \eqref{signed} is sufficient only.

For clarity, one possible rigorous radial truncation for this test is as follows. Use the Dirichlet space of degree-two fields harmonic outside $R_*$, where the squared norm is $\int|\nabla W|^2/(4\pi)$. Restricting to these fields suffices since the eigenfield belongs to this space. Let $J$ be restriction to phase space, so $JJ^*=\mathcal K$ on type two by the Newton potential identity, and $\|J\|\le\sqrt{3/5}$. Project orthogonally in field energy onto the span of the Riesz representatives of the five radial evaluations at each mesh radius $h,2h,\ldots,R_*$, with $R_*/h$ integral. These evaluations are bounded by the estimate preceding \eqref{bvest}. Denote the projection by $P_h$. Then
\[
 \|J(1-P_h)\|\le 4\sqrt{\pi\|p\|_\infty}\,h=:\delta_h .
\]
Indeed each remaining radial amplitude $w$ vanishes at the nodes. On the first interval bound $\int r^2|w|^2$ by $h^2\int|w|^2$, using the angular energy $6\int|w|^2$. On each later interval integration from its left node and Cauchy--Schwarz give the bound $4h^2\int r^2|w'|^2$, since the ratio of the endpoint radii is at most two. Sum in an orthonormal angular basis and use the weight $p$. For unit fields this gives
\[
 |q_z(W)-q_z(P_hW)|\le
 2\sqrt{6/5}\,(1+|z|/\eta)\delta_h .
\]
This follows by expanding the difference of the two quadratic forms and bounding the multiplier by $1+|z|/\eta$. Thus a finite matrix upper estimate, taking the maximum with zero for the projected unit ball, has an explicit radial error. For bounded $s,\eta$ the tail $|k|>K$ also costs $O(1/K)$ by \eqref{bvest} once $K$ is large enough that $|\omega|>2|z|$. The orbit integrals, frequency variation and behavior as $\eta$ decreases still require control.

\section{The field equation at real frequency}
Recall the field space $\mathcal H$, inclusion $J$ and free transport operator $T$ of Section~2. Thus $J^*g$ is the Newton field of $\beta g$, $JJ^*=\mathcal K$ and $J$ is compact. The adjoint here uses the original phase metric. The free operator $T$ has no nonzero eigenvalues. Indeed each free torus frequency is $k\Omega_r+j\Omega_\phi$ with integers $k,j$, now allowing also particle harmonics. On circular orbits put $m(r)/r^3=c+dr^2+O(r^4)$, where $c>0,d<0$ by strict central density curvature. The circular frequencies have expansions
\[
 \omega_c=\sqrt c+\frac d{2\sqrt c}r^2+O(r^4),\qquad
 \kappa_c=2\sqrt c+\frac{3d}{2\sqrt c}r^2+O(r^4).
\]
For particle functions, unlike position fields, the odd azimuthal weights must also be considered. On type two the possible azimuthal indices satisfy $|j|\le2$: rotating a phase point about its orbital normal advances the azimuth, and the restriction of the degree-two rotation representation to that circle has these five weights. Equivalently disintegrate the angular frames by Haar measure and take the degree-two matrix coefficients on the rotation group. Thus $3k+j\ne0$ for every nonzero pair. The circular limit and analyticity in Lemma~\ref{invariants} imply that each such level has zero action measure. A countable union still has measure zero.

For fixed $\lambda>0$ define
\[
 \mathcal D_\lambda=\left\{W\in\mathcal H:
  \sum_{k,j}\int\frac{|(JW)_{kj}|^2}{|\omega-\lambda|^2}\,d\nu<\infty\right\},
 \qquad C_\lambda W=(T-\lambda)^{-1}JW
\]
with orientation averaging understood and the inverse interpreted as division on its domain. A visible mode exists if and only if some $W\in\mathcal D_\lambda$ with nonzero exterior coefficient satisfies
\begin{equation}\label{fullfield}
 W=J^*(JW+\lambda C_\lambda W).
\end{equation}
Indeed for a mode, $g-JW=\lambda C_\lambda W$ by the free equation. Conversely $u=C_\lambda W$ is in the transport domain since $Tu=JW+\lambda u$. Set $g=JW+\lambda u$. Then $J^*g=W$, $\mathcal Bg=\lambda u$ and $T\mathcal Bg=\lambda g$. The exterior coefficient is proportional to the trace-free quadrupole by the Newton expansion. This proves both directions, including at critical actions. The inverse-square condition contains all the trace constraints by the local divergence argument. Pointwise vanishing by itself is weaker: for the model denominator $x^2+y^2$ even the smooth numerator $x$ gives a logarithmically divergent squared quotient near zero.

\smallskip\noindent\textbf{Compact tests with a controlled limiting order.}
Let $I$ be a compact positive frequency interval and $M$ a positive integer. In the formulas below $d=T-\lambda$, with functional calculus on the free transport space. Set
\[
 A_n=(d^2+n^{-2})^{-1/2},\qquad
 R_n=d A_n^2,\qquad D_n=n^{-2}A_n^2,\qquad
 e_n(\lambda)=\|D_n J\| .
\]
Then $e_n\to0$ uniformly on $I$. For fixed $\lambda$, $D_n$ tends strongly to zero by absence of a free atom. Compactness of $J$ gives norm convergence after composition. The functions $e_n$ are continuous and decrease, so compactness of $I$ gives uniform convergence.

There is a visible mode in $I$ if and only if for some \emph{fixed} $M$, arbitrarily large $n$ admit $\lambda\in I$, $\|W\|_{\rm Dir}\le1$ with
\begin{align}
 |W(R_*)|&\ge M^{-1},\qquad \|A_n JW\|\le M,\notag\\
 \|W-J^*(JW+\lambda R_n JW)\|_{\rm Dir}
 &\le \lambda M e_n(\lambda). \label{finitegraph}
\end{align}
The first norm is that of the five boundary coefficients. For necessity normalize the exact field, then take $M$ large enough for the boundary value and the norm of $u$. Since $R_n JW=(1-D_n)u$, the estimate follows by adjunction.

For sufficiency take a subsequence with $\lambda_n\to\lambda$ and $W_n$ weakly converging to $W$. The boundary evaluations converge and $JW_n\to JW$ in norm. The vectors $u_n=R_n JW_n$ have norm at most $M$ and converge weakly along a further subsequence. Their images $(T-\lambda_n)u_n=(1-D_n)JW_n$ tend strongly to $JW$. Weak closedness of the graph gives $(T-\lambda)u=JW$. The residual tends to zero, giving \eqref{fullfield} and a nonzero boundary value. This argument allows the frequencies and the trial fields to move together. Allowing $M$ to grow with $n$ would invalidate it.

There is an explicit radial discretization allowance. With $P_h,\delta_h$ as above, an exact witness of \eqref{finitegraph} gives a projected trial field $V=P_hW$ with the same boundary value, $\|A_n JV\|\le M+n\delta_h$, and
\[
 \|V-P_hJ^*(JV+\lambda R_n JV)\|_{\rm Dir}
 \le \lambda M e_n(\lambda)+\|J\|(1+\lambda n/2)\delta_h .
\]
Also $e_n\le\|D_n JP_h\|+\delta_h$. These follow from $\|R_n\|\le n/2$. Conversely if these projected tests are feasible along $n\to\infty$ with $n\delta_h\to0$ and fixed $M$, the same compactness argument applies, since the discarded output is at most $\delta_h(\|J\|+\lambda(M+n\delta_h))$. Thus refining the field space sufficiently fast preserves the equivalence. The matrix integrals still require enclosures. This result identifies a precise remaining problem: infeasibility for each fixed $M$ at sufficiently fine resolution. A bounded set of tested $M$ cannot exclude all weakly visible modes.

\subsection*{Uniform reconstruction and the exterior signal}
We normalize by particle energy. Normalizing instead by field energy would require division by a field norm that could be arbitrarily small. We first remove the integer $M$ from the visibility test without assuming equivalence of these normalizations.

\smallskip\noindent\textbf{A test with a single limit.}
Normalize $(g,g)=\langle\mathcal Bg,g\rangle=1$ and put $W=J^*g$. If $\|J\|^2\le B<1$, then
\begin{equation}\label{equip}
 \|g\|^2=1+\|W\|_{\rm Dir}^2,\qquad
 \|W\|_{\rm Dir}^2\le\frac{B}{2(1-B)},\qquad
 \lambda\|C_\lambda W\|=\|\mathcal Bg\|\le1 .
\end{equation}
The velocity-even and velocity-odd parts have equal energy, since velocity reversal is an isometry for the energy and sends the mode to the orthogonal eigenspace of opposite frequency. The odd part has zero density and energy $1/2$. Hence $\|W\|_{\rm Dir}^2\le B(1/2+\|W\|_{\rm Dir}^2)$. The last inequality uses $0<\mathcal B\le1$. In particular $\|W\|_{\rm Dir}\le1$ already for $B=3/5$.

For the compact interval $I$ in \eqref{finitegraph} let $b_n(I)$ be the supremum of $|W(R_*)|$ over $\lambda\in I$ and fields satisfying
\[
 \|W\|_{\rm Dir}\le1,\qquad \lambda\|A_n JW\|\le1,\qquad
 \|W-J^*(JW+\lambda R_n JW)\|_{\rm Dir}\le e_n(\lambda).
\]
Then
\begin{equation}\label{maxcriterion}
 \text{no visible mode in }I\quad\Longleftrightarrow\quad b_n(I)\longrightarrow0 .
\end{equation}
Every normalized visible mode is feasible at every $n$ by \eqref{equip}. Conversely if the supremum stays bounded away from zero on a subsequence, take near maximizers. The compactness proof of \eqref{finitegraph} applies with $\|R_n JW\|\le1/\min I$, yielding a mode with nonzero boundary value. The same equivalence holds on the radial meshes above with $n\delta_h\to0$, replacing the second right side by $1+\lambda n\delta_h$ and the third by $\|D_n JP_h\|+\delta_h+\|J\|(1+\lambda n/2)\delta_h$ and projecting the output. This controls reconstruction in the particle normalization. It does not impose a positive minimum on the signal of a visible mode.

\smallskip\noindent\textbf{Quantitative concentration at critical levels.}
For each fixed smooth seed and compact $I\subset(0,\infty)$ there are a finite integer $m\ge1$ and a constant $C$ such that, uniformly for $\lambda\in I$ and $0<r\le1$,
\begin{equation}\label{concentration}
 \|\mathbf1_{|T-\lambda|<r}J\|\le C r^{1/(2m)},
 \qquad e_n(\lambda)\le C n^{-1/(2m)} .
\end{equation}
Here $\mathbf1$ denotes the free spectral projection. The exponent is seed dependent.

\begin{proof}
Only finitely many harmonics meet the enlarged band. Ignore the zero harmonic for $r<\min I/2$. In $x=\sqrt a$, $y=\sqrt b$ the squared evaluation bound is $C/x$ and the action measure is bounded by $Cxy\,dx\,dy$. Thus it suffices to estimate ordinary planar sublevel areas. Each nonconstant branch has at each point of the closed action region a nonzero directional derivative of some finite positive order. Indeed for $b<R_*^2$ the divided-difference formulas extend analytically through the diagonal and the axes: $q$ is analytic in squared radius at the centre by iteration of the twice integrated radial equation on a small complex disc. The denominator in $D$ stays positive, and the formula $\Theta=\pi+xyJ(a,b)$ uses the analytic quotient in the angle formula. Nonconstancy follows from the circular expansion. The only remaining point with $b=R_*^2$ is $x=0$. For $j\ne0$ the derivative in $x$ there equals $j y L(0,b)/2$, and for $j=0$, $k\ne0$ use the strictly negative $b$ derivative of $\Omega_r$. Smooth continuation across the surface suffices here.

Choose finitely many small boxes with a fixed pure directional derivative of order $p$ bounded away from zero on each. On a line segment in its direction a sublevel set of length $d$ contains $p+1$ points separated by at least $d/(3p)$, by successive deletion of intervals. Comparing their divided difference with the derivative lower bound gives $d\le C r^{1/p}$. Integrate transversely and take the largest $p$ for $m$. This proves the first estimate, and summing dyadic shells with multiplier $D_n\le\min(1,n^{-2}|T-\lambda|^{-2})$ proves the second.
\end{proof}

On a regular patch take $m=1$. At a quadratic fold $x^2=\tau$ the area is $O(\sqrt r)$ uniformly in the displacement $\tau$. A nondegenerate saddle in two variables gives $O(r(1+|\log r|))$ by integrating the strip $|xy-\tau|<r$ first in $y$. An isolated nondegenerate extremum gives $O(r)$ in polar coordinates. These local statements use smooth coordinates with bounded Jacobian on compact patches. For a unit-energy mode one also has $\|\mathbf1_{|T-\lambda|<r}JW\|\le r/\lambda$ from the divided field. Concentration alone does not show that $b_n(I)$ tends to zero.

\smallskip\noindent\textbf{Division along merging resonance curves.}
Use compact interior action charts with $a>0$, $b-a>0$, and phase density bounded above and below. Suppose the denominator is a smooth nonvanishing factor times $z^2-d(v)^2$ in transverse and tangential coordinates $(z,v)$, with both roots in a larger fixed chart where the trace is known. Allow $d=0$ and require a uniform lower bound on the factor. For modal fields and one such harmonic, on the smaller chart $K$,
\begin{equation}\label{doublehardy}
 \|(C_\lambda W)_{kj}\|_{L^2(K)}
 \le C_K\bigl(\sqrt\eta\,\|g\|+\eta^{-1/2}\|W\|_{\rm Dir}\bigr),
 \qquad 0<\eta<1/4 .
\end{equation}
The constant is independent of the distance between the roots. This covers a quadratic critical curve on its resonant side. For a saddle use $z^2-v^2=\tau$ with $\tau\ge0$, interchanging coordinates for the opposite sign and shrinking the patch to keep both roots in the larger one.

\begin{proof}
For $f(c)=0$ on a fixed interval, division by $z-c$ costs at most $2\|f'\|_2$ in $L^2$ by integrating $f'(c+t(z-c))$ from zero to one and using the dilation factor $t^{-1/2}$. The derivative of the quotient costs at most $(2/3)\|f''\|_2$ by the additional factor $t$. Divide first at $d$ and then at $-d$ to get the bound $(4/3)\|f''\|_2$. At a double root the second trace, $f'(0)=0$, follows for almost every such slice from square integrability of the exact quotient and one-dimensional $H^2$ regularity. This uses the modal equation.

To bound the numerator let $w$ be one radial amplitude written as a function of squared radius. On a slightly enlarged interior radial interval its $H^1$ norm is controlled by field energy and its $H^2$ norm by $C(\|g\|+\|W\|_{\rm Dir})$ by the radial Poisson equation and Cauchy--Schwarz in velocity. The orbital transform on the chart is a sum of integrals of the form
\[
 \int_0^1 w(a+(b-a)t)\,\frac{p(a,b,t)}{\sqrt{t(1-t)}}\,dt .
\]
Indeed use $t=(1-\cos u)/2$ on each half orbit. The phase and time factors in $p$ have bounded action derivatives through order two and their $t$ derivatives cost at most $C/\sqrt{t(1-t)}$ there. This follows by differentiating the smooth $u$ parametrization on the enlarged compact chart. For each $t$, composition with the affine argument maps radial $L^2$ boundedly to chart $L^2$, uniformly, by integrating in whichever of $a,b$ has coefficient at least $1/2$. Smooth action changes on the compact charts preserve this estimate.

After two action derivatives only the terms with $w''$ need attention. On the two endpoint intervals of length $\eta$ the weight has integral $O(\sqrt\eta)$. In the middle replace $w''$ by $\partial_t w'/(b-a)$ and integrate by parts. The boundary values of the weight and the integral of its absolute derivative, including the differentiated factors, cost $O(\eta^{-1/2})$. Apply the same affine composition bound to $w'$, also at the two boundary values of $t$. Smooth approximation gives the estimate for $H^2$ amplitudes. Combining the two divisions with this bound proves \eqref{doublehardy}.
\end{proof}

Consequently a finite uniform cover by such charts and regular charts, with a bounded complementary division estimate, would imply $\|g\|\le C_I\|W\|_{\rm Dir}$: use $g=JW+\lambda C_\lambda W$, choose $\eta$ small and absorb the first term. Regular charts require only the first division and the $H^1$ estimate. On the opposite side of a fold there is a specific obstruction. For the denominator $z^2+d^2$, subtract $f(0)+zf'(0)$. The remainder obeys the double-root bound, but the two removed terms cost up to $\sqrt{\pi/2}\,d^{-3/2}|f(0)|$ and $\sqrt{\pi/2}\,d^{-1/2}|f'(0)|$ respectively, by integration on the real line. No real roots force these traces to vanish. This prevents an unconditional field-normalized conclusion from the local argument alone.

\section{Regular frequencies and the size of the obstruction}\label{regularbands}
We fix the smooth seed throughout. All compact frequency intervals below are positive. A useful distinction is between infinitely many distinct frequencies with diminishing signals and a single eigenspace that couples very weakly to the tide. The latter already obstructs \eqref{maxcriterion}.

\begin{theorem}[Regular bands]\label{reg}
On each compact interval there is a finite set of thresholds, determined by the free orbital frequencies, with the following properties on every compact subinterval $K$ avoiding them.
\begin{enumerate}
\item Every type-two mode with frequency in $K$ satisfies
\[
 \|g\|_{\mathcal X}\le C_K\|J^*g\|_{\rm Dir}.
\]
The sum of the dimensions of the corresponding eigenspaces is finite.
\item If $K$ contains no type-two eigenfrequency, then $b_n(K)=O_K(n^{-1/2})$. The scalar measure $\mu_E$ is absolutely continuous there.
\end{enumerate}
Consequently $\mu_E$ has no singular continuous part. The exact linear step response satisfies
\[
 1-r(t)=\sum_{\lambda\ne0}\mu_E(\{\lambda\})e^{-it\lambda}+o(1)
 \qquad(t\to+\infty).
\]
The series converges absolutely and uniformly. Thus in the absence of visible modes the linear step response converges pointwise to one. \end{theorem}
The nonlinear window approximation in \cite[Theorem~11]{SB} is only for bounded fast times. For comparison, Had\v zi\'c and Schrecker \cite{HSrelax} obtain quantitative decay for radial dynamics with a central point mass.

\begin{proof}
\emph{Thresholds.}
Take a slightly larger compact positive interval. Only finitely many branches $\omega=k\Omega_r+j\Omega_\phi$, $j=0,\pm2$, can reach it. Work on the closed triangle with curved outer edge in $x=\sqrt a$, $y=\sqrt b$, given by $0\le x\le y$, $E(x^2,y^2)\le E_*$. Retain vertex values, all values where the full gradient vanishes on the closed region, and the stationary values along the open radial and diagonal edges. Intersect this set with the enlarged interval. No tangency of a regular level to the open energy edge needs to be counted. The odd azimuthal weights of general particle functions do not enter this list. Indeed $JW$ has only even weights, and on the odd weights the modal equation is free, with no nonzero free eigenvalue by Section~5.

Off $(0,R_*)$ there are local analytic extensions as in the proof of \eqref{concentration}, including through the open energy edge. The radial and diagonal restrictions are analytic, so locally each has only finitely many stationary values, even if constant. At $(0,R_*)$ the radial restriction is $(k+j/2)\Omega_r$. If its value is positive, its $y$ derivative is nonzero by \eqref{turnest}, excluding both stationary points along that edge and full critical points nearby. Otherwise a neighborhood misses the enlarged positive band. This handles the only vertex at which the analytic extension may fail.

For clarity, a nonconstant real analytic function $f$ of two variables has locally only one possible critical value near a critical point. Translate it to the origin, complexify and choose axes $(s,t)$ so that $f_t(0,t)$ is not identically zero. Choose a small circle in $t$ enclosing only its zero at zero and no zeros on the circle. For small $s$ the roots of $f_t$ inside, with multiplicities, form a monic polynomial with holomorphic coefficients. Indeed the power sums are contour integrals of $t^q f_{tt}/f_t$ divided by $2\pi i$. The same argument with $f_s^q$ in place of $t^q$ gives a polynomial for the values of $f_s$ on those roots. On a sufficiently small punctured $s$-disc the number of distinct roots of the first polynomial is constant (use the rank of the Sylvester matrix with its derivative, or the linear case directly). The multiplicity of zero in the second polynomial is also constant by its coefficients. Hence locally the distinct roots are holomorphic, by separating circles and taking the mean of the enclosed roots, and those with $f_s=0$ stay so by continuity and the fixed multiplicities. Along each such branch $df/ds=0$. Continue towards zero along a radius. Every root tends to zero, so the critical value is $f(0,0)$. This proves the assertion. A finite subcover of the compact part mapping into the enlarged interval now gives finiteness.

\emph{Free spectral density in a regular chart.}
The orbital measure in $dx\,dy$ is a smooth strictly positive factor times
\[
 \beta\,xy(y^2-x^2)\,dx\,dy
\]
away from the vertices. Indeed in the two root equations the derivatives in $a,b$ at the roots have magnitudes $(b-a)D(a)$ and $(b-a)D(b)$, and the determinant in $E,l^2$ has magnitude $2(b-a)$. Take $\tau=\omega$ as one coordinate. Along a radial or diagonal edge use $u=x$ or $u=y-x$, respectively. The nonzero tangential derivative gives a chart. The density is then $u$ times a smooth positive factor, so differentiation at fixed $u$ leaves $\sqrt u$ untouched.

On the open energy edge choose either $x$ or $y$ as $u$ so that $(\tau,u)$ is a smooth chart, possible since the full gradient does not vanish. This works even if the level is tangent to the edge. Here $x>0$ and $y>x$. The geometric density and its reciprocal are locally bounded with bounded first derivatives. With $s=E_*-E$, the remaining square root is
\[
 \sqrt{\beta}=(\sigma+s/2)^{1/2}s^{-3/4}\exp(-\sigma/(2s))\quad(s>0).
\]
Its extension by zero is smooth. For a smooth spatial test function the orbital average extends locally across this edge by the simple turning points and smooth flow. Multiplication by the extended factor gives zero trace and no boundary term in the weak $\tau$ derivative, irrespective of the shape of the slices. When the derivative hits this factor, estimate the average in phase volume without $\beta$, using bounded velocity volume. All constants here are for a fixed seed.

Use a finite smooth partition with sum of squares one near the levels over $K$, with supports inside the coordinate neighborhoods. Include the cutoff, square root of the coordinate density and orientation measure in the orbital coefficient, writing the resulting map as $L(\tau)W$ in a fixed transverse $L^2$ space (direct sum over charts and indices). Then
\[
 \|L(\cdot)W\|_{H^1_\tau(L^2)}\le C_K\|W\|_{\rm Dir}.
\]
To verify the derivative estimate, start at apoapsis in a reference plane with position $(y,0,0)$ and velocity $(0,x\sqrt{D(0)},0)$. At radial angle $\theta$ flow for time $P\theta/(2\pi)$ and rotate in the plane through $\psi-\Omega_\phi P\theta/(2\pi)$. This parametrizes the torus with uniform angles $(\theta,\psi)$, up to a choice of angle origins. Rotate the plane by its orientation frame. The position map has bounded first coordinate derivatives for angles in a fixed period by smooth dependence of the Cartesian flow and the formulas for $P,\Theta$. In particular no derivative of a polar angle at an inner turning radius is required. Changing the angle origin only changes coefficient phases, and we work throughout in this gauge. For smooth $W$ differentiate under the angular integral at fixed angles. Cauchy--Schwarz bounds the squared derivative by angular averages of $C(|W|^2+|\nabla W|^2)$, apart from the density factors just treated. Integrating back in phase volume bounds these terms by field energy, using bounded velocities and local $L^2$ control by the spatial Sobolev inequality. For general fields approximate in $\dot H^1$ by smooth spatial functions projected to angular degree two. The estimates use only local spatial $H^1$ control, so the approximants need not be harmonic in the exterior. Applying the estimate to differences gives convergence in the chart $H^1$ space, and convergence in phase $L^2$ identifies its limit. The edges themselves have phase measure zero.

It follows that $L(\tau)$ is bounded and $1/2$-H\"older in operator norm by one-dimensional integration. If $W=J^*g$ for a mode at $\lambda\in K$, then $L(\lambda)W=0$ by inverse-square integrability. Dividing on either side of $\lambda$ costs at most twice the $L^2$ norm of the derivative, by the first division in the proof of \eqref{doublehardy}. Indeed for a Hilbert-valued slice $a$ with $a(\lambda)=0$, integration by parts against $-1/(\tau-\lambda)$ on the right gives $\|a/(\tau-\lambda)\|_2\le2\|a'\|_2$. The inner boundary term tends to zero since $\|a(\lambda+h)\|^2/h\le\int_\lambda^{\lambda+h}\|a'\|^2$. The left side follows by reflection. Outside the charts division is uniformly bounded by separation, since the partition covers a neighborhood of the compact level set and all sufficiently large $|k|$ are uniformly separated. Thus $\|C_\lambda W\|\le C_K\|W\|_{\rm Dir}$, proving the reconstruction bound. Any infinite energy-orthonormal sequence of modes would be weakly null also in the original norm, so $J^*g$ would tend strongly to zero by compactness, a contradiction. This argument includes invisible modes since a zero field would give a free eigenvector.

\emph{Boundary values of the field equation.}
Put $F(z)=J^*T(T-z)^{-1}J$. Near $K$, $F$ has continuous upper boundary values in operator norm. Locally the singular integral is
\[
 \int \frac{\tau}{\tau-z}L(\tau)^*L(\tau)\,d\tau .
\]
The rest is separated. Insert a smooth frequency cutoff equal to one near $K$ if needed. Subtract the numerator at $\operatorname{Re}z$ on a symmetric interval of fixed small radius. The remainder on a radius $r$ costs $O(\sqrt r)$ uniformly, and the constant integrates explicitly. This gives the principal value plus $i\pi\lambda L(\lambda)^*L(\lambda)$ at $\lambda+i0$. Each operator $F(z)$ for $\operatorname{Im}z>0$ is compact by factorization through $J$. The boundary operators are therefore compact as norm limits. Here the operator real and imaginary parts mean $(F+F^*)/2$ and $(F-F^*)/(2i)$ respectively. If $W=F(\lambda+i0)W$, taking imaginary parts forces $L(\lambda)W=0$. The same division proves $W\in\mathcal D_\lambda$, so the equation is exactly \eqref{fullfield}. Indeed $(T-\lambda-i\eta)^{-1}JW$ converges in phase norm to $C_\lambda W$ by domination by the square-integrable quotient. This proves the boundary identity in both directions. A nonzero kernel vector reconstructs a nonzero mode since its field is $W$. Hence on a compact band without eigenfrequencies the inverse is uniformly bounded by the compact operator alternative and continuity.

The real part of the operator $F(\lambda+i/n)$ differs from $J^*(J+\lambda R_n J)$ by $J^*D_nJ$. Direct integration of the chart bound gives $\|D_nJ\|=O_K(n^{-1/2})$ since $\int_{\R}(1+n^2t^2)^{-2}dt=\pi/(2n)$. The imaginary part applied to a feasible field has norm at most
\[
 n^{-1}\|A_nJ\|\,\|TA_nJW\|=O_K(n^{-1/2}),
\]
because $\|A_nJ\|=O_K(\sqrt n)$ by the same integration and $\|TA_nJW\|\le\|JW\|+1$. The residual in \eqref{maxcriterion} therefore bounds $\|(1-F(\lambda+i/n))W\|$ by $O_K(n^{-1/2})$. Inverting and taking the boundary trace gives the claimed rate.

Finally extend $H_E$ harmonically with decay outside the seed ball, calling the field $H^e$. For $u=(D_B-z)^{-1}D_Bv$ we have $(T-z)u=TJ(J^*u+H^e)$, so
\[
 J^*u=(1-F(z))^{-1}F(z)H^e,\qquad
 h(z)=\langle J^*u,H^e\rangle_{\rm Dir}/\|v\|_B^2 .
\]
For nonreal $z$, injectivity of $1-F(z)$ follows by the same reconstruction with $g=T(T-z)^{-1}JW$: a nonzero kernel field would yield a nonreal eigenvalue of the energy self-adjoint operator. Compactness gives surjectivity. By spectral calculus $h(z)=\int t/(t-z)\,d\mu_E(t)$, since $(u,v)=\langle u,H_E\rangle$. Here $u$ is energy-orthogonal to the zero space and $JH^e=H_E$ on the particles. The transport equation is legitimate since $J$ maps into the transport domain. Near the eigenfrequency-free band the Cauchy transform $(h(z)-1)/z$ thus has bounded continuous boundary values. Its imaginary part divided by $\pi$ gives the density there, by testing the Poisson integral against continuous compactly supported functions. To see why the exceptional set is countable, exhaust the positive axis by $[1/m,m]$ for integers $m\ge2$. Within each interval delete the finitely many thresholds and exhaust the remainder by countably many compact regular bands. Each contains only finitely many eigenfrequencies. A countable cover by the neighborhoods of invertibility therefore leaves only thresholds and locally finite eigenfrequencies on the positive axis. Velocity reversal fixes $v$ and conjugates $D_B$ to $-D_B$, so $\mu_E$ is even, and a continuous measure gives a countable set zero mass. The asserted expansion follows by the Riemann--Lebesgue lemma.
\end{proof}

\smallskip\noindent\textbf{The actual limit in \eqref{maxcriterion}.}
Let $\Gamma W=W(R_*)$ in the five boundary coordinates. On any compact positive interval $I$, including thresholds, we have
\[
 \lim_{n\to\infty} b_n(I)=
 \max_{\substack{\lambda\in I,\ D_Bg=\lambda g\\
 \|J^*g\|_{\rm Dir}\le1,\ \|\mathcal Bg\|\le1}}|\Gamma J^*g| .
\]
Zero is admissible. Indeed every vector on the right is feasible at every resolution by the exact reconstruction. Conversely the subsequence in the proof of \eqref{finitegraph} applied to a maximizing limsup gives $\|\lambda u\|\le1$ by weak lower semicontinuity and $\mathcal Bg=\lambda u$. This proves attainment and equality without assuming monotonicity. On a regular compact band only finitely many eigenspaces need be tested. The maximum is bounded since $\|\mathcal Bg\|\ge(2/5)\|g\|$. Within each one the visible signal can be maximized on the bounded set above. Individual unit vectors can still have arbitrarily small positive signals by mixing visible and invisible directions.

\smallskip\noindent\textbf{A uniform bound on the remaining atoms.} For a quantitative version take any $p\in\mathcal X_2$ with $P_0p=0$ and any uniformly energy-bounded family $\hat g=\hat g^\epsilon(t)$. For $\delta>0$ remove from $p$ just the terms $P_\lambda p$ with $\|P_\lambda p\|_B^2>\delta$, obtaining $p_\delta$. At most $\|p\|_B^2/\delta$ terms are removed. Then
\[
 \limsup_{\Theta\to\infty}\limsup_{\epsilon\downarrow0}\sup_t
 \frac1\Theta\int_0^\Theta
 |(U(\theta)\hat g(t),p_\delta)|^2\,d\theta
 \le \delta\sup_{\epsilon,t}\|\hat g(t)\|_B^2 .
\]
Indeed the averaged rank-one operator for $p_\delta$ converges in Hilbert--Schmidt norm to the sum of the rank-one operators of its individual atomic projections. Both the averaged operator and its claimed limit vanish on the orthogonal complement of the cyclic subspace generated by $p_\delta$. In that cyclic spectral representation the averaged kernel is the averaged exponential of the frequency difference, bounded by one and tending to the diagonal indicator in product $L^2$. The limiting operator norm is the largest remaining atomic mass, at most $\delta$. This controls only the tail after removing the finitely many large atoms.

\smallskip\noindent\textbf{Why regularity alone cannot finish the proof.}
An abstract example tests the implication. Take free multiplication by $\tau$ on $L^2([-1,1])$, a one-dimensional field space and $J1=f$, with $f$ even. Fix $\lambda=1/2$. Choose a smooth even bump on $0<|\tau|-\lambda<h$ supported away from the endpoints and normalize it by
\[
 \int_{-1}^1 \frac{\tau^2}{\tau^2-\lambda^2}|f(\tau)|^2\,d\tau=1 .
\]
Then $\|J\|^2=O(h)$ but $g=\tau f/(\tau-\lambda)$ satisfies $J^*g=1$ by parity and $T\mathcal Bg=\lambda g$. Its energy norm is at least $(\|J\|^{-2}-1)^{1/2}$. Thus the scalar field of the energy-normalized embedded eigenvector is positive and tends to zero along this family. The free level is regular and the field map is compact. This example does not model the Newton kernel. It shows why the remaining exclusion must use more information about the seed than free regularity, a small static norm and compactness.

\section{Scope and reproducibility}
The remaining question is whether any kernel of the real-frequency field equation couples to the exterior quadrupole. At regular frequencies an isolated eigenspace suffices to obstruct decay. Thresholds require the full division condition, even when pointwise traces vanish. The source archive includes the computational supplement \emph{Orbital Frequency Bounds for Shrinking Collisionless Bodies}, which gives partial exclusions using a different numerical basis. No interval calculation is used in Theorem~\ref{reg}. The archive includes those calculations and \texttt{embedded\_mode.py}, which verifies a piecewise polynomial version of the preceding example by rational integration.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}